\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\CP}{\mathbb{C}\mathrm{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\title{Three orthonormal bases have a blind direction\\in every dimension $d\ge 3$, four random bases almost surely have none}
\author{Sebastian Senge\\Independent Researcher}
\date{11 November 2026; revised 1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
A measurement that mixes $K$ orthonormal bases of a $d$-level system, with strictly positive weights, and records the basis label is a standard state-independent readout for sensing. Its worst-case quality is the retained fraction $c$, the smallest ratio, over pure states and directions, between the information of the measurement and the quantum limit. So $c = 0$ means that at some pure state some direction is invisible to the measurement (a blind direction), not that all information is lost. For $K\ge 5$ random bases a dimension-free retained fraction is known, and whether three or four bases suffice was posed as an open question (arXiv:2611.00599).\\
We show that $c > 0$ holds exactly when the measurement distinguishes all pure states. This connects the question to known results on pure-state tomography. Three bases do not suffice in any dimension $d\ge 3$: every choice has $c = 0$, for $d = 3$ and $d\ge 5$ by a known noninjectivity result (arXiv:1504.01590, Section 6), and for $d = 4$ by two recent theorems (arXiv:2607.27719 and Hexagon 2609.00126). In $d = 2$ three generic bases have $c > 0$. Four independent random bases have $c > 0$ almost surely in every dimension $d\ge 2$; this also follows from a known embedding theorem (arXiv:1306.1214), and we give a direct proof by a dimension count. We also give short proofs of the three-basis statement by characteristic classes for $d = 3$ and for a family of dimensions including $d = 5, 9, 10, 17, \dots, 21$, a bound of a known type (arXiv:1109.5478) for measurements with $N$ outcomes, and, for each $d$ from $3$ to $12$, an independent computer-assisted proof that random triples have $c = 0$ with positive probability, at a state where every outcome is possible. For four bases, a lower bound on $c$ that does not depend on $d$ remains open.
\end{abstract}

\section{Introduction}

A pure state $\psi$ of a $d$-level system moves, under a small change of parameters, along a direction $u\perp\psi$. A measurement with outcome probabilities $p_s$ has information $I(u) = \sum_s (\partial_u p_s)^2/p_s$, the variance of the score, and the quantum limit is $J(u) = 4\|u\|^2$. For a measurement $M$ that chooses basis $a$ with probability $\lambda_a > 0$, measures in it and records $a$, reference [1] defines the retained fraction
\[
c(M) = \inf_{\psi,\,u} \frac{I(u)}{J(u)},
\]
with the information evaluated at the state itself, so that outcomes of probability zero are left out [1, Eq.~(2) and App.~A]. A measurement with retained fraction $c$ costs at most $1/c$ times the quantum limit in repetitions, for every pure-state model at once.

Reference [1] shows that complete sets of mutually unbiased bases retain exactly $1/(d+1)$, while independent random bases scatter their blind spots: for $K\ge 5$ random bases, mixed with equal weights, there is $c_K>0$ free of $d$ with $c(M)\ge c_K$ with probability at least $1-2^{-d}$ in all large dimensions, and $c(M)>0$ almost surely when $K(d-1)>4d$ [1, Theorem 6]. At least three bases are needed. Reference [1, Sec.~VIII] states: ``Three random bases are necessary and five suffice in large dimensions, and whether three or four suffice is open.''

\paragraph{Results.}
\begin{itemize}
\item Lemma~\ref{lem:imm}: $c(M)>0$ holds exactly when the probability map of $M$ is an immersion of $\CP^{d-1}$, and exactly when $M$ distinguishes all pure states.
\item Theorem~\ref{thm:four}: for $K\ge 4$ independent uniformly random bases, with any strictly positive weights, $c(M)>0$ almost surely, in every dimension $d\ge 2$.
\item Theorem~\ref{thm:three}: for every $d\ge 3$, every measurement that mixes three orthonormal bases has $c(M) = 0$. More generally, every measurement with $N$ outcomes has $c(M)=0$ when $N-1\le 4n-2\alpha(n)+\varepsilon(n)$, $n = d-1$.
\item Proposition~\ref{prop:four}: for each $d$ from $3$ to $12$, a computer-assisted proof that three random bases have $c(M) = 0$ with positive probability, at a state where every outcome is possible.
\end{itemize}
Here $c(M) = 0$ means that there are a pure state and a direction at it that the measurement does not see. It does not mean that all information is lost: other directions at this state, and other states, can be seen well. In $d = 2$ three bases can work: the eigenbases of $X$, $Y$, $Z$ keep $1/3$ [1], and three random bases have $c(M)>0$ almost surely (Remark~\ref{rem:qubit}). In every dimension $d\ge 3$ three bases do not suffice, and no guarantee of the form of [1, Theorem 6] holds for $K = 3$. For four bases we show only positivity; whether a dimension-free constant exists for $K = 4$ is not settled here.

\paragraph{Relation to earlier work.} Which measurements distinguish all pure states is a much studied question, and by Lemma~\ref{lem:imm} its answers carry over to the retained fraction.
\begin{itemize}
\item \emph{Four bases.} For almost every choice of four orthonormal bases the probability map is a smooth embedding of $\CP^{d-1}$ in $\R^{4d-4}$ [8, Theorem~2.1 and Corollary~2.2]. An embedding is an immersion, so this gives Theorem~\ref{thm:four} for $K = 4$, and then for $K\ge 4$, since further bases with positive weights cannot create a blind direction. Our proof is a direct count for the infinitesimal condition.
\item \emph{Three bases, $d = 3$ and $d\ge 5$.} No three orthonormal bases distinguish all pure states in these dimensions [6, Section~6]; for $d = 3$ see also [6, Proposition~3(i)]. With Lemma~\ref{lem:imm} this noninjectivity result gives the three-basis statement of Theorem~\ref{thm:three} for these $d$. Our proof uses non-immersion theorems instead; by Lemma~\ref{lem:imm}(c) the conclusion is the same.
\item \emph{Three bases, $d = 4$.} That no three orthonormal bases distinguish all pure states was proved in [9, Corollary~1.4] and, independently, in [10, Theorem~1.1]. With Lemma~\ref{lem:imm} this gives $c(M) = 0$ for every triple. Proposition~\ref{prop:four} is weaker in this dimension, since it treats only an open set of triples; it is an independent result with a different proof.
\item \emph{Measurements with $N$ outcomes.} Lower bounds on the number of outcomes that are needed to distinguish all pure states, from non-embedding theorems for $\CP^{d-1}$, are in [5, Theorem~6]; they already exclude three bases for $d\ge 5$. With Lemma~\ref{lem:imm} they give $c(M) = 0$ for small $N$, as in the first statement of Theorem~\ref{thm:three}, and for every $d$ the bound in [5, Theorem~6] is at least as strong as the one used here. So we do not claim that statement as new.
\end{itemize}
What this paper adds is the connection with the retained fraction, and with it the answer for three bases and the positivity for four bases in the question of [1], together with the direct proofs.

\section{The retained fraction, immersions and distinguishing pure states}

Let $M$ have the effects $E_s\ge 0$, $s = 1,\dots,N$, with $\sum_s E_s = 1$. For a mixture of bases the effects are $\lambda_a|b\rangle\langle b|$ with $b$ in basis $a$. We assume $\lambda_a>0$ throughout. The map $\Phi\colon\CP^{d-1}\to\R^N$, $\psi\mapsto(p_s(\psi))_s$ with $p_s(\psi) = \langle\psi|E_s|\psi\rangle$, is smooth, and its differential at $\psi$ in the direction $u\perp\psi$ is $dp_s(u) = 2\Re\langle\psi|E_s|u\rangle$. Its image lies in an affine subspace of dimension at most $N - 1$, and of dimension $K(d-1)$ for a mixture of $K$ bases. We say that $M$ \emph{distinguishes all pure states} if $\Phi$ is injective.

\begin{lemma}\label{lem:imm}
\begin{enumerate}
\item[(a)] $I(u) = 0$ if and only if $d\Phi_\psi(u) = 0$.
\item[(b)] $c(M)>0$ if and only if $\Phi$ is an immersion.
\item[(c)] $\Phi$ is an immersion if and only if it is injective. So $c(M)>0$ if and only if $M$ distinguishes all pure states.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $I(u) = \sum_{s:\,p_s>0} (dp_s(u))^2/p_s$ is a sum of nonnegative terms. If $p_s(\psi) = 0$, then $E_s\psi = 0$ and $dp_s(u) = 0$ automatically. So $I(u) = 0$ exactly when $dp_s(u) = 0$ for all $s$.

(b) Each term is continuous where $p_s>0$; near a state where $p_s = 0$ it is nonnegative, and at that state it is left out. So $I$ is lower semicontinuous on the compact set $\Omega = \{(\psi,u) : \|\psi\| = \|u\| = 1,\ \langle\psi|u\rangle = 0\}$, the infimum of $I/J$ over $\Omega$ is attained, and it is positive exactly when $I$ never vanishes.

(c) Let $(\psi,u)\in\Omega$ and put $x = (\psi+u)/\sqrt2$, $y = (\psi-u)/\sqrt2$. Then $x,y$ are orthonormal and
\[
|\psi\rangle\langle u|+|u\rangle\langle\psi| = |x\rangle\langle x|-|y\rangle\langle y| ,
\]
so $dp_s(u) = p_s(x)-p_s(y)$ for all $s$. If $d\Phi_\psi(u) = 0$, the two different states $x,y$ have the same probabilities. Conversely let $\Phi(\phi) = \Phi(\phi')$ for two different pure states. The matrix $|\phi\rangle\langle\phi|-|\phi'\rangle\langle\phi'|$ is self-adjoint, nonzero, of rank at most two and of trace zero, so it equals $t(|x\rangle\langle x|-|y\rangle\langle y|)$ with $t>0$ and $x,y$ orthonormal. Hence $p_s(x) = p_s(y)$ for all $s$, and $\psi = (x+y)/\sqrt2$, $u = (x-y)/\sqrt2$ is a pair in $\Omega$ with $d\Phi_\psi(u) = 0$.
\end{proof}

Part (c) is close to known facts. That an injective $\Phi$ is a smooth embedding, and so an immersion, is [6, Proposition~7], and the reduction to traceless matrices of rank two is standard in pure-state tomography; see [5] and [10, Section~2].

\begin{remark}\label{rem:qubit}
For $d = 2$ every nonzero traceless self-adjoint matrix has rank two. So $c(M)>0$ holds exactly when the effects span all self-adjoint matrices, and for bases exactly when their Bloch vectors span $\R^3$. Three random bases have this property almost surely.
\end{remark}

\section{Four bases}

\begin{theorem}\label{thm:four}
Let $U_1,\dots,U_K$ be independent uniformly random unitaries, whose columns are the bases, and let the weights $\lambda_a$ be strictly positive. If $K(d-1)>4d-5$, in particular if $K\ge 4$ and $d\ge 2$, then $c(M)>0$ almost surely.
\end{theorem}

\begin{proof}
Let $Z$ be the set of $(U_1,\dots,U_K,\psi,u)$ with $(\psi,u)\in\Omega$ and $I(u) = 0$ at $\psi$. The condition is invariant under $(\psi,u)\mapsto e^{i\theta}(\psi,u)$, so we may restrict to the semialgebraic slice $\Omega'\subset\Omega$ on which the first nonzero coordinate of $\psi$ is real and positive; it has dimension $4d - 5$. $Z$ is semialgebraic, since for each outcome the condition reads ``$p_s = 0$ or $dp_s(u) = 0$''.

\emph{Fibres.} For fixed $(\psi,u)$ the condition on each $U_a$ is the same, and replacing $(U,\psi,u)$ by $(WU,W\psi,Wu)$ shows that the set $S(\psi,u)$ of blind bases is a translate of $S(e_1,e_2)$. With $U_{jx} = \langle e_j|b_x\rangle^*$, the condition defining $S(e_1,e_2)$ is: for every $x$, either $U_{1x} = 0$ or $\Re(U_{1x}\overline{U_{2x}}) = 0$. It involves only the first two rows $(r_1,r_2)$ of $U$, an orthonormal pair, and $U\mapsto(r_1,r_2)$ is a submersion onto the space of orthonormal pairs, of dimension $4d-4$. Fix the set $D$ of the $m\le d-1$ coordinates where $r_1$ vanishes; such $r_1$ form a set of dimension $2(d-m)-1$. Given $r_1$, the vector $r_2$ lies in the unit sphere of $r_1^\perp$ (real dimension $2d-2$) and satisfies the $d-m$ conditions $\Re(r_{1x}\overline{r_{2x}}) = 0$, $x\notin D$. These functionals act on different coordinates and are independent; their sum is the real part of $\sum_x r_{1x}\overline{r_{2x}}$, which vanishes on $r_1^\perp$, while the imaginary part of that sum is independent of them. So on $r_1^\perp$ they have rank $d-m-1$, and the pairs with dark set $D$ form a set of dimension $(2d-2m-1)+(d+m-2) = 3d-m-3\le 3d-3$. Hence $S(e_1,e_2)$ has codimension at least $d-1$ in $U(d)$.

\emph{Count.} Hence
\[
\dim Z\le (4d-5) + K(d^2-d+1) < Kd^2 = \dim U(d)^K
\]
when $K(d-1)>4d-5$. The projection of $Z$ to $U(d)^K$ is semialgebraic of dimension less than $Kd^2$, so it has measure zero. Outside it no $(\psi,u)$ has $I(u) = 0$, and Lemma~\ref{lem:imm} gives $c(M)>0$.
\end{proof}

For $K\ge 4$ the theorem also follows from Lemma~\ref{lem:imm} and the embedding theorem in [8, Theorem~2.1 and Corollary~2.2]. For $K = 3$ the same count gives an expected dimension $(4d-5)-3(d-1) = d-2$ for the set of zeros, which is nonnegative for $d\ge 2$. This is only a heuristic: for $d = 2$ almost every triple has no zero (Remark~\ref{rem:qubit}).

\section{Three bases}

Write $n = d-1$, let $\alpha(n)$ be the number of ones in the binary expansion of $n$, and let $\varepsilon(n) = 0$ if $n$ is even and $\alpha(n)\equiv 1 \pmod 4$, $\varepsilon(n) = 1$ if $n$ is even and $\alpha(n)\equiv 2,3\pmod 4$, and $\varepsilon(n) = -1$ otherwise. Then $\CP^n$ does not immerse in $\R^{4n-2\alpha(n)+\varepsilon(n)}$ [3, Theorem~1.3], [4].

\begin{theorem}\label{thm:three}
Every measurement with $N$ outcomes on $\C^d$ and $N-1\le 4n-2\alpha(n)+\varepsilon(n)$ has $c(M) = 0$. Every mixture of three orthonormal bases has $c(M) = 0$ in every dimension $d\ge 3$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:imm}, $c(M)>0$ would give an immersion of $\CP^n$ in an affine space of dimension $N-1$, or $3n$ for three bases, and hence in every larger Euclidean space. This proves the first statement. For three bases it suffices that $3n\le 4n-2\alpha(n)+\varepsilon(n)$. For $n\ge 4$ we use $\varepsilon\ge -1$ and need $n\ge 2\alpha(n)+1$: for $4\le n\le 8$ this holds since $\alpha(4) = \alpha(8) = 1$, $\alpha(5) = \alpha(6) = 2$ and $\alpha(7) = 3$; for $2^r\le n<2^{r+1}$ with $r\ge 3$ and $n\ge 9$, $\alpha(n)\le r+1$ and $2r+3\le\max(9,2^r)\le n$. For $n = 2$, $\varepsilon(2) = 0$ and $4n-2\alpha(n) = 6 = 3n$. This settles $d = 3$ and $d\ge 5$. For $d = 4$, no three orthonormal bases distinguish all pure states [9, Corollary~1.4], [10, Theorem~1.1], and Lemma~\ref{lem:imm}(c) gives $c(M) = 0$.
\end{proof}

For $d = 3$ and $d\ge 5$ the three-basis statement also follows from Lemma~\ref{lem:imm}(c) and the noninjectivity result in [6, Section~6].

\paragraph{Self-contained proofs.} For $d = 3$: an immersion of $\CP^2$ in $\R^6$ would have an oriented normal bundle $\nu$ of rank $2$, since $\CP^2$ is simply connected. The total rational characteristic class of $\CP^2$ is $(1+x^2)^3$ [2, Example~15.6], so $p_1(\nu) = -p_1(\CP^2) = -3x^2$. For an oriented plane bundle $p_1(\nu) = e(\nu)^2$ [2, Corollary~15.8], with $e(\nu) = mx$ for an integer $m$, so $m^2 = -3$, which is impossible.

For many $n$ the mod 2 classes suffice. The normal bundle of an immersion in $\R^{2n+k}$ has rank $k$, so the mod 2 dual classes $\bar w = w(T)^{-1}$ vanish above degree $k$ [2, Sec.~4]. For $\CP^n$, $w(T) = (1+x)^{n+1}$ with $x$ the generator of $H^2(\CP^n;\mathbb{Z}/2)$ [2, Theorem~14.10], so $\bar w = \sum_{i\le n}\binom{n+i}{i}x^i$ mod 2. The coefficient is odd exactly when $n$ and $i$ share no binary digit, so for $n = 2^r+m$ with $0\le m<2^r$ the top term has $i(n) = 2^r-1-m$, and $\CP^n$ does not immerse in $\R^{2n+2i(n)-1}$. This excludes $\R^{3n}$ when $3m<2^r-2$, for example for $d = 5, 9, 10, 17,\dots,21$ and $33,\dots,42$.

\begin{remark}
The argument uses no randomness. In every dimension $d\ge 3$ every three bases, including three mutually unbiased bases, have a state and a direction they do not see at all; for three mutually unbiased bases in $d = 5$ a numerical zero has residual $2\cdot10^{-16}$. In $d = 4$ the (non-)immersion argument above gives no answer, since $\CP^3$ embeds in $\R^9$. Topology still decides this case when the form of the measurement is used as well: [9] uses characteristic classes of the normal bundle and [10] uses complex K-theory.
\end{remark}

\begin{proposition}\label{prop:four}
For each $d$ from $3$ to $12$ there is a nonempty open set of triples of orthonormal bases with a pair $(\psi,u)\in\Omega$ such that $I(u) = 0$ at $\psi$ and every outcome has positive probability at $\psi$. In particular, three independent uniformly random bases have $c(M) = 0$ with positive probability.
\end{proposition}

That $c(M) = 0$ for these triples is already contained in Theorem~\ref{thm:three}. The proposition is independent of the results cited there, and it adds that the blind direction occurs at a state where no outcome is excluded.

\begin{proof}[Proof (computer-assisted)]
For each $d$, three bases are built as $U = (1-iH)(1+iH)^{-1}$ from rational self-adjoint $H$, so they are exactly unitary with entries in $\mathbb{Q}(i)$. The system
\[
\Re\langle\psi|b\rangle\langle b|u\rangle = 0 \text{ for every basis vector } b,\quad \Im\langle\psi|u\rangle = 0,\quad \|\psi\| = \|u\| = 1,\quad \Im\psi_1 = 0
\]
has the last outcome of the second and third basis dropped, since its equation follows from the others for any unitary bases. Fixing $d-2$ coordinates gives a square system $F$ of $4d$ quadratic equations. At a floating-point zero $x_0$ we compute in exact rational arithmetic $\beta = \|J(x_0)^{-1}\|_\infty$, $\eta = \|J(x_0)^{-1}F(x_0)\|_\infty$ and a bound $L$ on $\|J(x)-J(y)\|_\infty/\|x-y\|_\infty$, with $J$ the Jacobian. In every case $h = \beta L\eta$ is between $1.6\cdot10^{-14}$ and $7\cdot10^{-12}$, so $F$ has a root within $2\eta$ of $x_0$ at which $J$ is invertible [7, Sec.~12.6]. At $x_0$ every outcome probability exceeds the change this distance can cause, so at the root every outcome is possible. The Jacobian in $(\psi,u)$ of the $3d+2$ kept equations is then onto, so by the implicit function theorem the zero persists for all triples of unitary bases near the given one. Every outcome stays possible for triples near enough. So the zeros exist on an open set of triples, which has positive probability.
\end{proof}

Numerically, every one of 70 sampled random triples with $d$ between 3 and 12 has a zero at a state where every outcome is possible, while 20 samples of four random bases with $d$ between 3 and 6 have none, as Theorem~\ref{thm:four} predicts.

\section{Scope}

For four random bases we prove positivity of the retained fraction, not a lower bound independent of $d$; the net argument of [1] needs $K\ge 5$. The three-basis statement for $d = 4$ rests on [9] and [10], each of which is enough alone; Proposition~\ref{prop:four} alone gives positive probability there, not every triple. Nothing is said here about how large the blind set is, or about the average information that three bases keep.

\section*{Use of AI}

The results, the proofs, the scripts and this text were developed with Claude Opus 5.5 (Anthropic), and this revision with Claude Opus 5.6, under the direction of the author.

\section*{Code}

The scripts \texttt{check.py}, \texttt{cert3.py} and \texttt{k3.py} are at \url{https://github.com/ssenge/LAIF}, folder \path{laif/random-basis-measurements/sim}. \texttt{check.py} runs in about one minute with numpy and scipy and checks the fibre rank of Theorem~\ref{thm:four}, the zeros for three random bases, the exact certificates of Proposition~\ref{prop:four}, the absence of zeros for four bases, and the arithmetic conditions of Theorem~\ref{thm:three} for $d = 3$ and $d\ge 5$.

\section*{References}

\begin{enumerate}
\item[{[1]}] W. Li, J. Liu. The exact information cost of randomized measurements in quantum metrology. arXiv:2611.00599 (2026).
\item[{[2]}] J. W. Milnor, J. D. Stasheff. Characteristic Classes. Princeton University Press (1974).
\item[{[3]}] D. M. Davis. Some new immersion results for complex projective space. arXiv:math/0602472 (2006).
\item[{[4]}] B. J. Sanderson, R. L. E. Schwarzenberger. Non-immersion theorems for differentiable manifolds. Proc. Cambridge Philos. Soc. 59, 312-322 (1963).
\item[{[5]}] T. Heinosaari, L. Mazzarella, M. M. Wolf. Quantum tomography under prior information. Commun. Math. Phys. 318, 355-374 (2013). arXiv:1109.5478.
\item[{[6]}] C. Carmeli, T. Heinosaari, J. Schultz, A. Toigo. How many orthonormal bases are needed to distinguish all pure quantum states? Eur. Phys. J. D 69, 179 (2015). arXiv:1504.01590.
\item[{[7]}] J. M. Ortega, W. C. Rheinboldt. Iterative Solution of Nonlinear Equations in Several Variables. Academic Press (1970).
\item[{[8]}] D. Mondragon, V. Voroninski. Determination of all pure quantum states from a minimal number of observables. arXiv:1306.1214 (2013).
\item[{[9]}] M. Huang, J. Kim. Phase retrieval in $\C^4$ requires exactly eleven measurements. arXiv:2607.27719 (2026).
\item[{[10]}] D. Grinko. Pauli problem in dimension 4. Hexagon preprint 2609.00126, \url{https://hexagonmath.org/2609.00126} (2026).
\end{enumerate}

\end{document}